\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\chooseTwo}[1]{\binom{#1}{2}}
\newcommand{\word}[1]{\mathrm{#1}}
\newcommand{\one}{\mathrm{1}}
\title{Minimal realizations of periodic subtraction games:\\sharp bounds and gaps in cardinality}
\author{Zackary Loevseth\\\small Independent research}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A subtraction table is minimal for a Sprague--Grundy function if no proper
subset realizes that function. A shortest table minimizes the number
of moves. We show that if a purely periodic full Sprague--Grundy function
has shortest table of size three, every inclusion-minimal realization
has at most five moves. The bound is sharp, and the least period attaining
five is 23. The proof forces the original moves except for one block-word
family, in which all minimal tables are characterized by interval covers.
In contrast, for every integer \(a\ge2\) we construct a purely periodic
game whose losing set determines its entire Sprague--Grundy function and
whose only minimal tables have sizes \(4\) and \(a+2\). This yields arbitrarily
long gaps in the size spectrum at shortest size four, including when
infinite subtraction tables are allowed. Separately, an exact census of
purely periodic losing sets through period 24 finds the first missing
cardinality at period 19; the first gapped outcome class in this census
whose every realization has one common Grundy function occurs at
period 22. The unbounded theorems have analytic proofs; the bounded
census has exhaustive checks reproduced in independent AI-assisted verification.
\end{abstract}

\section{Introduction}
For normal-play single-heap subtraction, a move table is a set of positive
integers. Different tables may induce the same losing positions or the same
entire Grundy sequence, and an inclusion-minimal table need not have the
smallest possible cardinality. These equivalences are different in general:
equality of the full sequence implies equality of the losing set, not the
converse. We study the possible cardinalities of inclusion-minimal tables
in each equivalence class, under periodicity from heap zero.

Lomi\v{c}~\cite[\S4.1, \S4.4.5]{lomic} used hitting sets to analyze
nim-equivalent subtraction rules and investigated the range between the
smallest and largest source sizes. Maki~\cite[Theorems 1.1--1.4 and 2.1]{maki}
developed realization criteria and extremal elements for common losing
sets. In particular, order convexity between comparable realizations does
not imply interpolation between incomparable inclusion-minimal ones.
Liu~\cite[Theorem 1]{liu} constructed games with a four-move shortest
realization and arbitrarily large inclusion-minimal tables, even preserving
the full nim sequence. The construction has minimal tables of consecutive
sizes; Liu asks on p.~4 whether an unbounded minimal size can occur when
the shortest size is three.

Our main theorem answers that question negatively, giving the sharp
bound five and the first attainable period. We use the pure three-move
classification of Manabe~\cite[Theorem 54, Lemma 4 and Tables 1--2]{manabe} for its nonadditive
outcome cases, and a local argument in the remaining additive case.
Appendix~\ref{app:classification} gives the needed classification input
in the original integer units, with an elementary proof following the
credited source's reverse recurrence and obstruction strategy. Thus the
shortest-three theorem does not require accepting an unproved external
classification.
The flexible block words and their safe expansions have precedents in
Ho~\cite[\S2, Table 4]{ho}; the extremal analysis here addresses minimal
realizations after original moves may have been discarded, not merely
safe additions. The other main contribution is a two-endpoint family
with no intermediate minimal sizes, rather than an unbounded difference
alone. We also describe a computational first-occurrence result for
outcome equivalence.

\section{Periodic reduction and private requirements}\label{sec:reduction}
All intervals in this paper contain integers. Write \([u,v)\) for the
half-open interval with left endpoint \(u\), and \([u,v]\) for the closed
interval. A table \(S\subseteq\ZZ_{>0}\), finite or infinite, has its
Grundy function \(g_S\) given by
\[
g_S(n)=\mex\{g_S(n-d):d\in S,\ d\le n\},\qquad n\ge0.
\]
There is no pass. The set on the right is finite at each heap. A position
is losing precisely when its value is zero. A function or losing set
is \emph{purely periodic} if it is periodic from heap zero; a least
period is its smallest positive period.

\begin{lemma}[First-period reduction]\label{lem:reduction}
Let \(g\) be a nonnegative integer-valued function of positive integer
period \(p\ge1\) on the nonnegative integers. A table \(S\) realizes \(g\) if and only if
\begin{enumerate}
\item for every \(d\in S\) and residue \(i\in[0,p)\), \(g(i)\ne g(i+d)\);
\item for every \(0\le n<p\) and \(0\le v<g(n)\), some \(d\in S\)
satisfies \(d\le n\) and \(g(n-d)=v\).
\end{enumerate}
In particular each inclusion-minimal realization is contained in
\([1,p)\). Within a realizing finite table a move is indispensable
if and only if it is the sole witness for some requirement in (2).
\end{lemma}
\begin{proof}
Necessity is the mex rule, evaluated at sufficiently large heaps for
(1). For sufficiency, a witness at \(n\) works at \(n+kp\) by shifting
its target by \(kp\). Induct on heap size. All moves \(\ge p\) may be
removed together without removing any first-period witness. Dropping
a move never breaks (1), so precisely those moves with private
requirements are indispensable. This is the finite hitting-set
description applied over a period~\cite{lomic}.
\end{proof}

There is a parallel version for losing sets. Let \(0\in Z\subseteq[0,p)\)
be the losing residues, and define
\[
 A=[0,p)\setminus\{(z-z')\bmod p:z,z'\in Z\},\qquad
 H_n=\{d\in A:n-d\in Z\}\quad(n\in[0,p)\setminus Z).
\]
In \(H_n\) subtraction is ordinary, not cyclic. A table realizes the
losing set if and only if all moves have residues in \(A\) and it meets
every \(H_n\). Indeed, forbidden residues would link two losses, and
the first-period winning heaps must have legal options to losses.
The witnesses lift by periods, proving the converse inductively.
Consequently losing-set minima also lie in \([1,p)\), and each move
of a minimal table has a heap whose menu is met only by that move.
This periodic realization criterion is a specialization of the
known common-outcome framework~\cite{maki,liu}.

A useful forcing test is common to both notions: if \(n=d+y\) has a
legal option to a zero \(y\) via one of the original moves \(d\),
then \(n\) is winning. If every other zero \(z\le n\) gives a forbidden
difference \(n-z\), every realization must contain \(d\). Every
positive difference of two zero positions is forbidden, as is its
negative modulo any outcome period. We may extend the zero indicator
periodically to negative integers for this exclusion test: sufficiently
large period shifts put both endpoints at genuine heaps. When we
exhibit an option, however, the target must be nonnegative.

\section{The shortest-three bound}
\begin{theorem}\label{thm:three}
Suppose that a purely periodic full Grundy function has shortest
realization of cardinality three. Every inclusion-minimal realization
has cardinality at most five. The smallest possible least period of a word admitting a five-move
minimum is 23. Exactly two words of that least period admit such a
minimum, with one five-move minimum each. Sections~\ref{sec:cover}--\ref{sec:count} characterize all minima
in the flexible family.
\end{theorem}

\subsection{Cases from a shortest triple}\label{sec:cases}
Fix a shortest triple \(a<b<c\) and put \(H=a+b\). The initial
zero run \([0,a)\) and the heap \(a\) force the move \(a\).
Below \(c\) the game uses only \(a,b\). The pair has period \(H\),
not necessarily least, with zero set
\[
R=\{z\in[0,b):z\bmod 2a<a\}
\]
in its first period; its ones are \(R+a\) and its remaining values
are twos. Below \(b\) this follows from alternating blocks of length
\(a\); from \(b\) to \(H-1\) the move \(b\) reaches a zero and the
move \(a\) lies below \(b\). The two shifts are opposite on the
\(H\)-circle and avoid every equal-value pair: for the lower classes
this follows by the alternating blocks and \(\max R<b\); the twos
occupy one interval of length at most \(a\). Lemma~\ref{lem:reduction}
proves the formula.

For \(m\ge1\), \(0\le e\le a\), define
\[
 L=2ma,\quad D=L-a,\quad w=a+e,\quad p=2L-a+e,\qquad
 F(a,m,e)=(0^a1^a)^m(2^a3^a)^{m-1}2^a3^e .
\]
Powers of digits denote repetitions. We verify the following special
cases in Section~\ref{sec:cover}.
\begin{itemize}
\item For \(c=H\) and \(b=(2m-1)a+e\), the word is \(F(a,m,e)\).
The remaining additive shape has \(b=2ma+e,\ 0<e<a\).
\item For \(b\le2a\) and \(c<H\), if \(c\le2a\) the pair \(a,c\)
has word \(0^a1^a2^{c-a}\) of period \(a+c\).
The move \(b\) is compatible since \(b,a+c-b\ge a\);
this contradicts shortest size three. Otherwise the word is
\(F(a,1,c-2a)\).
\end{itemize}

Now take \(c\ne H\), \(\rho=c\bmod H\). When \(\rho=a\) or \(b\)
the shift is already a pair shift. If \(b\le2a\), all \(\rho\in[a,b]\)
avoid equal-value pairs by the interval lengths. In these cases
\(c\ge H\), and the pair already realizes the sequence. Set these
aside, as well as the cases above and odd multiples \(b\) of \(a\).

The following necessary possibilities are the outcome portion of the
pure three-move classification~\cite[Theorem 54, Lemma 4 and Tables 1--2]{manabe},
proved in Appendix~\ref{app:classification} in the original integer units.
In column A,
\(c+a\) is an outcome period, with no zero on \([c,c+a)\). In column B,
\(c+b\) is an outcome period, and every zero below \(c+b\) has residue
in \(R\) modulo \(H\). The odd-multiple case uses period \(c+b\)
and its more explicit zero description below.
\begin{center}
\small
\begin{tabular}{@{}p{.23\linewidth}p{.24\linewidth}p{.44\linewidth}@{}}
\toprule
Shape of \(b\) & A & B\\
\midrule
\(a<b\le2a\) & \(\rho=0\) or \(\rho>b\) & \(b-a\le\rho<a\)\\
\((2m+1)a+e\), \(m\ge1,\ 0<e<a\) &
\(\rho=b-2a\)& \(\rho\bmod 2a\in[e,a]\), \(\rho\ne a\)\\
\(2ma+e\), \(m\ge1,\ 0<e<a\)&
\(\rho=b-2a\)& \(\rho\bmod 2a\in[a,a+e]\), \(\rho\le b+e\), \(\rho\ne a\)\\
\(2ma\), \(m\ge2\)& \(\rho=b-2a\)& \(\rho=3a,5a,\ldots,b-a\)\\
\bottomrule
\end{tabular}
\end{center}
For applying the classification, if \(f=\gcd(a,b,c)\), the original
outcome is obtained by replacing each symbol of that of the reduced
triple by \(f\) copies. A move \(fd\) on \(fn+r\) corresponds exactly
to \(d\) on \(n\) for \(0\le r<f\). Pure periodicity of the stretched
word implies pure periodicity of the reduced one by taking a period
multiple divisible by \(f\). The reduced smallest-move-one case
uses Manabe's Table 2. In the fourth row, \(b=2ma\) with \(m\ge2\),
no primitive nonadditive purely periodic triple with reduced smallest
move at least two occurs: this row comes exclusively from dilation of
Table 2, with \(\gcd(a,b,c)=a\). The first-row boundary \(b=2a,\rho=0\)
and the odd-multiple case with residue zero modulo \(2a\) also include
dilated Table 2 cases. Appendix~\ref{app:classification} covers these
original-unit rows directly, without a gcd reduction. Only the stated
outcome periods and zero classes are used, not claims about the high values.
No alternative realizing table is assumed to respect this dilation.

\subsection{Rigidity outside the flexible family}
If a nonempty zero block \([s,s+t)\), \(t\ge1\), and the initial zero
block \([0,a)\) occur, all differences in \([s-a+1,s+t)\) are zero
differences. In particular, the positive differences in that interval
are forbidden moves.
We use this repeatedly.

\paragraph{Forcing the second move.}
Until the odd-multiple paragraph, assume \(b\) is not an odd multiple
of \(a\); an even multiple may take \(e=a\) in the first shape below.
For \(b=(2m+1)a+e,\ m\ge0,\ 0<e\le a\), outside the block cases above,
\(c>H\). For the second and fourth rows this follows from
\(\rho\le b\), while in the first row the close case was set aside.
Use \(n=H-1\), desired zero \(a-1\). For \(z=q<a-1\), \(n-z\)
is the difference of zeros \(H,q+1\). For \(z=2ia+q\) with
\(1\le i\le m,\ 0\le q<a\), the difference is
\(2(m+1-i)a+e-1-q\), within \(a-1\) of a full zero-block start
in \(R\). Hence every alternative is forbidden.
For \(b=2ma+e,\ 0<e<a\), use \(n=b\), desired zero \(0\).
For \(z=2ia+q>0\) in \(R\), \(b-z=2(m-i)a+e-q\).
For \(i>0\) this lies within \(a-1\) of a full block start
\(2(m-i)a\), including the initial block at zero when \(i=m\)
(then \(b-z=e-q\in[1,e]\)). For \(i=0\) it lies in the forbidden interval
\([2ma-a+1,2ma+e)\) from the partial zero block. This argument
also applies when \(c<H\).

\paragraph{Forcing the third move in the additive shape.}
Suppose \(c=H,\ b=2ma+e,\ 0<e<a\). For every \(0\le t<b\),
heap \(b+t\) has a zero option via \(b\) if \(t\in R\), and via
\(c\) otherwise, because then \(t-a\in R\). Thus \([b,2b)\)
contains no zero. For \(0\le t<a-e\), all options of \(2b+t\)
are winning: the \(b\)-option is in \([b,2b)\), the \(c\)-option
\(b-a+t\) is in an odd block below \(b\), and the \(a\)-option
can itself reach the zero \(b-2a+t\) via \(c\).
Consequently \([2b,2b+a-e)\) consists of zeros.

Extend the outcome periodically to integers. For \(0\le t<a\),
\(t-2a\) is nonzero since its translates by \(b,c\) are
\(a\) apart in \([0,b)\), and one is zero. The zero at \(t\)
also excludes zeros at \(t-a,t-c\). The \(a\)- and \(b\)-options
of \(t-a\) are \(t-2a,t-c\), both nonzero, hence
\(t-a-c\) is zero. Comparing with the zero at 0 forbids
every difference from \(c+1\) through \(c+a\).

Use \(n=(2m+2)a=c+a-e<2b\), with desired zero \(y=a-e\).
For \(z=2ia+q\in R\), \(i\ge1\), the difference \(n-z\)
is that of the zeros \(2(m+1-i)a,q\). For \(z=q<y\) use the
forbidden interval just proved. For \(q>y\) set \(u=q-y\),
\(1\le u\le e-1\). With \(t=\max(0,a-e-u)<a-e\),
\[
 2b+t-(c-u)=(2m-1)a+e+u+t\in[2ma,2ma+e),
\]
so \(c-u\) is a difference of zeros too. This forces \(c\).

\paragraph{Nonadditive rows.}
In each case choose \(n=c+y,\ y\in R\). We establish that
\(n-H\) is a nonnegative zero below \(c\).
Then any \(z\ge H\) zero below \(n\) gives a forbidden
difference \(n-z\), since \(z-H\) is zero by the pair prefix
or by column B's residue property. In A there are no zeros
on \([c,c+a)\). It remains to consider \(z=2ia+q\in R\),
\(0\le q<a\). For any outcome period \(P\), forbidding
\(P-n+z\) also forbids \(n-z\).

\emph{A, rows 1, 2, 4.} Take \(y=a-1,\ P=c+a\), with \(c>H\).
In row 1 the residue of \(n\) is \(a-1\) if \(\rho=0\),
otherwise \(\rho-b-1\), in \(R\). In rows 2 and 4 write
\(b=(2m+1)a+e,\ 0<e\le a\); the residue is \(2ma+e-1\in R\).
For \(q<a-1\), the complementary difference \(z+1\) is
zero since the blocks are full. For \(q=a-1,\ i\ge1\)
only rows 2 and 4 occur; adding the zero \(a-e\) to
\(c-2ia\) gives a zero below \(c\) of residue \(2(m-i)a\).
The only unexcluded target is \(y\).

\emph{A, row 3.} Take \(y=0\), \(c>H\);
\(\rho=2(m-1)a+e\in R\). For \(z>0,\ i<m\),
adding \(t=\max(0,q-e)<z\) to \(c-z\) gives a zero
below \(c\) of residue \(2(m-1-i)a+\max(0,e-q)\).
For \(i=m,\ q<e\), the residue of \(c-z\) is
\((2m-1)a+2e-q\); adding \(t=\max(0,a-2e+q)\)
gives residue \(2ma+\max(0,2e-q-a)\) in the partial
block, below \(c\) as an actual heap. Both added \(t\)'s
are initial zeros, excluding the alternatives.

\emph{B, rows 1 and 2.} Write \(b=(2m+1)a+e,\ 0<e<a,\ m\ge0\),
\(\rho=2ja+u,\ e\le u\le a,\ 0\le j\le m\).
Take \(y=2ma\) and \(P=c+b\);
\(c>H\), and for \(j=0\) we have \(u<a\) and \(n\) has
residue \(2ma+u\), while for \(j>0\) its residue is
\(2(j-1)a+u-e\). Both are in \(R\).
For \(i<m\), the complement \(b-y+z=(2i+1)a+e+q\)
is within \(a-1\) of the full zero-block start \(2(i+1)a\).
For \(i=m,\ q>0\), it is \(b+q\), the difference of zeros
\(H,a-q\).

\emph{B, rows 3 and 4.} Write \(b=2ma+e\), allowing \(e=0\)
in row 4, and \(\rho=(2j+1)a+u,\ 0\le j\le m,\ 0\le u\le e\).
Take \(y=(2m-1)a-1\) and \(P=c+b\).
For \(j=0\), \(u\ge1,\ c>H\), and \(n\) has residue
\(2ma+u-1\) in a partial zero block. For \(j\ge1\),
\(\rho+y\ge H\) and subtracting \(H\) gives
\((2j-1)a+u-e-1\), in the full block at \(2(j-1)a\).
This also proves the required property of \(n-H\) when \(c<H\).
The complement is \((2i+1)a+e+1+q\).
For \(i<m-1\) it is within \(a-1\) of the full zero-block
start \(2(i+1)a\). For \(i=m-1,\ q=a-1\) the target is \(y\);
otherwise the complement is \(b-\delta\), where
\(\delta=a-1-q\in[1,a)\). If \(e>0\) this is in
\([2ma-a+1,2ma+e)\), excluded by the partial block;
if \(e=0\), \(c\ge H+3a\) and the zeros \(H+a-\delta,2a\)
have this difference. For \(i=m\) necessarily \(q<e\).
If \(c>H\), then \(c\ge H+a+1\) and the complement
\(H+1+q\) is a zero below \(c\). If \(c<H\), then \(\rho=c>b\)
forces \(j=m,\ u<e\); the original difference
\(2ma+u-1-q\in[2ma-a+1,2ma+e)\) is forbidden.

\paragraph{Odd multiples.}
Let \(b=(2m+1)a,\ m\ge1,\ c\ne H,\ c=2ja+r,\ 0\le r<2a\).
If \(r=a\) the single move \(a\) suffices. Otherwise use
\(P=c+b\). Below \(c\) the zero phases are \(q<a\) modulo \(2a\).
The outcome classification proved in Appendix~\ref{app:classification} gives the later zeros
below \(P\) exactly at \(c+t,\ 0\le t<b\),
\(t\bmod 2a\ge a,\ (r+t)\bmod2a<a\).
Thus for \(z=2ia+q\), the zeros are
\begin{center}
\begin{tabular}{llll}
\toprule
& Full blocks & Partial blocks & Partial phases\\
\midrule
\(r<a\)&\(i<j\)&\(j\le i\le j+m\)&\([0,r)\)\\
\(r>a\)&\(i\le j\)&\(j<i\le j+m\)&\([r-a,a)\)\\
\bottomrule
\end{tabular}
\end{center}
To force \(c\), choose \(y=0\) for \(r<a\) and \(y=a-1\)
otherwise. All zeros below \(n=c+y\) are below \(c\)
and \(n-2a\) is zero. Subtracting \(2a\) from both endpoints
excludes all \(z\ge2a\), leaving \(z<a\).
If \(0<r<a,\ z>0\), add \(\max(0,z-r)<z\) to \(c-z\)
to reach a zero below \(c\). If \(r=0\), \(c>H\) since
\(c\ne H\); the complement \(b+z=H-(a-z)\) excludes \(z>0\).
For \(r>a,\ z<a-1\) the complement \(b-a+1+z\) is in
the full zero block \([b-a,b)\).

To force \(b\) when \(r<a\), use \(n=P-2a\), desired zero
\(c-2a\). The complement \(z+2a\) is zero by the table
unless \(i=j-1,\ q\ge r\), because \(z<n\) implies
\(i\le j+m-1\). In the exception \(q=r\) is the desired
target; for \(q>r\) the original difference \(b+r-q\)
lies in \([b-a,b)\). When \(r>a\), take \(n=P-r\),
desired zero \(2ja\). For \(i<j\) the complement \(z+r\)
is within \(a-1\) of the full block start \(2(i+1)a\).
For \(i\ge j\), the difference is \((2(m+j-i)+1)a-q\);
for \(q>0\) this is a positive zero below \(b\), and
for \(q=0\) only \(i=j\) is possible.

In all rigid cases each of the three moves is forced. Since
the original triple realizes the full sequence, it is the
only inclusion-minimal realization.

\subsection{The complete cover criterion in the flexible family}
\label{sec:cover}
Let \(F=F(a,m,e)\) and retain \(L,D,w,p\) from
Section~\ref{sec:cases}. Set
\[
 X=\bigcup_{0\le i<m}[2ia,2ia+a).
\]
The four value classes in the first period are \(X,X+a,X+L\)
and \((X+L+a)\cap[0,p)\). All equal-value differences come
from \(X-X\); these are the intervals of radius \(a-1\)
about \(2ia\), \(-m<i<m\).
Below \(D\) their only positive holes are odd multiples
of \(a\), and the reflected intervals start at \(p-D+1\).
Hence the compatible moves below \(p\) are precisely
\begin{center}
\begin{tabular}{lll}
\toprule
Category&Move&Range\\
\midrule
low&\((2i+1)a\)&\(0\le i\le m-2\)\\
central&\(D+r\)&\(0\le r\le w\)\\
high&\(D+2ha+w\)&\(1\le h\le m-1\)\\
\bottomrule
\end{tabular}
\end{center}
High moves are the reflected lows. When \(m=1\) both outer
lists are empty and \(a\) is central.

A compatible table \(T\subseteq[1,p)\) containing \(a\)
realizes \(F\) if and only if
\begin{equation}\label{eq:cover}
 [D,p)\subseteq X+T,
\end{equation}
with ordinary, unwrapped sums. The heaps on \([L,p)\)
need both zero and one options; reaching ones is equivalent
to reaching zeros at the heap shifted down by \(a\).
The two demand intervals join because \(p-L\ge a\).
Move \(a\) takes ones to zeros and threes to twos.
These are precisely the mex witnesses.
In this special family preserving the zeros is already
sufficient, as \([D,L)\) consists of ones served by \(a\),
and every zero-compatible move is fully compatible.

For \(c=H,\ b=D+e\), the moves \(a,D+e,D+w\) satisfy
\eqref{eq:cover}. Translate by \(-D\) to the demand
\([0,L+e)\); the latter two moves give adjacent length-\(a\)
intervals starting at \(e,w\), repeated at spacing \(2a\),
and \(a\) fills the initial gap. In the close case
\(b\le2a<c<H\) put \(m=1,\ e=c-2a\); offsets
\(0,b-a,c-a=w\) have gaps at most \(a\), filling the translated
demand. This proves the identifications asserted earlier.
The word \(F\) has least period \(p\), as there is exactly one
cyclic transition from values \(\ge2\) to values \(<2\).
Parameters are unique from the first nonzero at \(a\),
first 2 at \(L\), and length \(p\).
Except for \(m=1,e=0\) (a pair word), \(F\) has shortest size
three, by the displayed additive realization and the presence
of a 3, which requires at least three distinct options.

For \(m=1\), the central offsets must contain \(0,w\);
adjacent gaps have size at most \(a\), and in a minimal
table every two adjacent gaps sum to more than \(a\).
The latter is exactly the nondeletion test at an interior
move. Because \(w\le2a\), at most four offsets occur:
four gaps would have consecutive pairs with total
greater than \(2a\). For \(e>0\) the three-move choices
have one interior offset in \([e,a]\).
The four-move choices have interior offsets \(t,u\)
with \(1\le t<e,\ a<u\le a+t\). Thus there are
\(a-e+1\) triples and \(\chooseTwo{e}\) quadruples.

Now assume \(m\ge2\). In coordinates translated by \(-D\),
the support of any move is its sum with \(X\) intersected
with the demand interval \([0,L+e)\).
Each support consists of length-\(a\) intervals (truncated
at the demand endpoint if necessary) at left endpoints:
\begin{center}
\begin{tabular}{ll}
\toprule
Category&Left endpoints\\
\midrule
low \(i\)&\(2aj,\ 0\le j\le i\)\\
central \(r\)&\(2aj+r,\ 0\le j\le m-1\)\\
high \(h\)&\(2aj+w,\ h\le j\le m-1\)\\
\bottomrule
\end{tabular}
\end{center}
The low supports are nested, and so are the high supports.
Thus besides \(a\) a minimal table has at most one additional
low and one high. Write \(\ell\) for the largest low index
(possibly zero). The interval \([a,2a)\) requires central
moves. Their minimum and maximum offsets \(u,v\) satisfy
\(u\le a\le v\) and adjacent gaps are at most \(a\).
A gap greater than \(a\) after \(r\) would leave \(r+a\)
in \([a,2a)\) uncovered because the next offset is at most
\(2a\). These conditions apply also to a single center.
For each \(j\), the centers unite to \(2aj+[u,v+a)\).
The forced move \(a\) fills the initial gap. If \(v<w\)
one high is required to fill the final gap, and any high
fills it. If \(v=w\), all highs are redundant.

When \(v-u\ge a\), there are no gaps between successive
central blocks, so no extra low is needed. When \(v-u<a\)
the intermediate gaps are
\[
 2aj+[v-a,u),\qquad 1\le j\le m-1 .
\]
Each is in the first \(a\) positions of its block. Lows
reach it exactly for \(j\le\ell\). A high \(h\) can reach
it only for \(j\ge h+1\), by spilling \(e\) positions from
the preceding block. As \(\ell\le m-2\), the last gap
requires \(u\le e\) and a high, implying \(v<w\).
All gaps are then filled if and only if \(h\le\ell\):
the first one missed by lows has \(j=\ell+1\).
This is a necessary and sufficient test, including after a
proposed deletion.

\subsection{Sizes and equality cases}\label{sec:count}
Continue with \(m\ge2\), always including the forced \(a\).
For a minimal cover of span \(v-u\ge a\), no extra low
occurs; keep one arbitrary high if \(v<w\) and none
otherwise. After deleting the minimum center, coverage
persists exactly when the new minimum is \(\le v-a\):
the remaining span is then at least \(a\), and \(v-a\le a\).
A short span cannot cover without a second low.
With two centers their span must be \(a\) (the gap is at
most \(a\)), and both are required.
With at least three let \(t\) be the second; minimality
requires \(t>v-a\). If there were four or more centers,
those from \(t\) to \(v\) would have span less than \(a\),
making an interior center redundant. Exactly three
centers \(u<t<v\) remain; the middle one is indispensable
if and only if \(v-u>a\). Deleting \(v=w\) fails by the
missing high. For \(v<w\), deleting \(v\) fails exactly
when \(t-u<a\), since equality would leave a covered
span \(a\).

For span \(<a\) the extremes alone give the same central
supports, so at most two centers occur. Exactly one
extra low \(\ell\) and one high \(h\), with
\(1\le h\le\ell\le m-2\), are required by the gaps.
A singleton center is possible exactly at \(a\) with \(e=a\).
With two centers, exclude pairs containing this feasible
singleton. These deletion rules also establish sufficiency.

The two five-move types are consequently the following:
\begin{enumerate}
\item \textbf{Type I.} Forced \(a\), one high \(h\), and three
central offsets \(u<t<v<w\) such that
\(t-u<a,\ v-t<a,\ v-u>a\). In particular \(u<a<v\).
There are \(m-1\) high choices. If \(v-u=a+s\), there
are \(e-s\) eligible starting offsets and \(a-s-1\)
ways to split the span into two positive gaps less than \(a\).
\item \textbf{Type II.} Forced \(a\), one low \(\ell\), one
high \(h\), \(1\le h\le\ell\le m-2\), and two central
offsets \(u<v\) satisfying
\(a\le v<w,\ v-a<u\le e,\ u<a,\)
and \(v>a\) or \(e<a\).
If \(e<a\) choose \(1\le u\le e,\ 0\le v-a<u\);
if \(e=a\) choose \(1\le u<a,\ 1\le v-a<u\).
\end{enumerate}
The actual moves are as listed in Section~\ref{sec:cover}.
Thus for \(m\ge2\), the numbers \(N_k\) of minimal
\(k\)-move tables are
\begin{align*}
 N_3&=1,\\
 N_4&=(m-1)e+ae-\chooseTwo{e+1}
       +\one_{\{e=a\}}\chooseTwo{m-1},\\
 N_5&=(m-1)\sum_{s=1}^{\min(a-2,e-1)}
            (a-s-1)(e-s)\\
    &\qquad+\chooseTwo{m-1}
       \begin{cases}
        \chooseTwo{e+1},&e<a,\\
        \chooseTwo{a-1},&e=a .
       \end{cases}
\end{align*}
Empty sums are zero; \(\one_{\{e=a\}}\) is 1 if \(e=a\) and 0 otherwise. The unique triple has \(v=w,\ u=e\).
The four-move cases are two centers with \(v<w\), three
with \(v=w\), or the short-span singleton. In the middle
case \(0\le u<e,\ e<t\le u+a\); summing \(u+a-e\)
gives the middle term. The formulas thus include all
sizes, not only the maximal one.

Type I requires \(a\ge3,\ m\ge2,\ e\ge2\), and Type II
requires \(a\ge2,\ m\ge3,\ e\ge1\). Since
\(p=(4m-1)a+e\), either type requires \(p\ge23\), with
equality only at the componentwise lower bounds.
Each such choice gives exactly one five-move table:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
\((a,m,e)\)&Shortest&Minimal five\\
\midrule
\((3,2,2)\)&\(\{3,11,14\}\)&\(\{3,9,11,13,20\}\)\\
\((2,3,1)\)&\(\{2,11,13\}\)&\(\{2,6,11,12,17\}\)\\
\bottomrule
\end{tabular}
\end{center}
The corresponding words are
\[
\word{00011100011122233322233},\qquad
\word{00110011001122332233223}.
\]
In increasing order of the five moves, the private zero
options \(n\mapsto z\) are
\[
 (3\mapsto0,\ 16\mapsto7,\ 12\mapsto1,\ 14\mapsto1,\ 22\mapsto2)
\]
and
\[
 (2\mapsto0,\ 14\mapsto8,\ 19\mapsto8,\ 13\mapsto1,\ 22\mapsto5).
\]
The first uses centers \(0,2,4\), high 1; the second
centers \(1,2\), \(\ell=h=1\), \(e=1\).
The cover tests prove realization and the witnesses give
minimality directly; a 3 rules out every smaller
shortest size. The bound and equality claims of
Theorem~\ref{thm:three} follow. The archived independent
catalog enumerated 12,529 distinct shortest-three words
through least period 96 and agreed with the formulas;
this bounded enumeration is a check, not the proof
of Theorem~\ref{thm:three}.

\section{Arbitrarily many missing sizes at shortest size four}
\begin{theorem}\label{thm:gap}
For each integer \(a\ge2\), set \(p=5a+2\), and let the
periodic losing residues be \(Z=[0,a-1]\cup\{2a\}\).
Write
\[
 b=2a+1,\quad c=3a+1,\quad h=4a+2,\quad
 G=\{a,b,c\},\quad I=[2a+2,3a].
\]
The losing word has least period \(p\). Its exactly two
inclusion-minimal realizing tables, even among arbitrary
positive move sets, are
\[
 B=G\cup\{h\},\qquad C=G\cup I .
\]
Their cardinalities are \(4,a+2\). Every realizing table
also has the same full Grundy function, of least period
\(p\). Hence the same two minima exhaust the full
nim-equivalence class, and for \(a\ge4\) the consecutive
\(a-3\) sizes between them are absent.
\end{theorem}
\begin{proof}
A positive period \(q<p\) must have \(q\in Z\) since 0 loses.
For \(q<a\), shifting \(a-1\) by \(q\) leaves \(Z\);
for \(q=2a\), shifting 1 by \(q\) leaves \(Z\).
Both contradict periodicity. The forbidden residues are
the differences of the block with itself,
\([-(a-1),a-1]\), and \(\pm[a+1,2a]\) from the isolated
loss and block, taken modulo \(p\).
The safe residues are exactly
\[
 A=\{a\}\cup[2a+1,3a+1]\cup\{h\}=G\cup I\cup\{h\}.
\]
Heap \(a\) forces \(a\), heap \(b\) forces \(b\);
at \(4a\) ordinary differences to the zero block run
through \([3a+1,4a]\), and the one to the isolated
loss is \(2a\). Only \(3a+1=c\) is safe, so \(c\)
is forced. The three moves serve respectively
\[
\begin{array}{c|l}
 a &[a,2a-1]\cup\{3a\}\\
 b &[2a+1,3a]\cup\{4a+1\}\\
 c &[3a+1,4a]\cup\{5a+1\}.
\end{array}
\]
The uncovered winners are exactly \([4a+2,5a]\).
For each such \(n\), the moves reaching the zero block
are those in \([n-a+1,n]\cap A=\{h\}\); subtracting
\(n-2a\) reaches the isolated loss. Therefore
\(H_n=\{h,n-2a\}\). Their distinct alternatives \(n-2a\)
range exactly over \(I\). Including \(h\) covers all these
heaps; omitting it requires every member of \(I\).
Section~\ref{sec:reduction} proves that every realization
is safe modulo \(p\) and contains at least one of \(B,C\)
as actual moves, and that every such table realizes the losses.
The tables are incomparable and \(I\) has \(a-1\) elements,
so they are exactly the minima.

For the full Grundy statement, consider the repeated word
\[
 0^a1^a0\,2^{a-1}1\,3^{a-1}2^2\,4^{a-2}3^2.
\]
Its first-period fibers are
\[
 V_0=Z,\quad V_1=Z+a,\quad
 V_2=[2a+1,3a-1]\cup[4a,4a+1],\quad
 V_3=V_2+a,\quad V_4=[4a+2,5a-1].
\]
Within \(V_0,V_1\), all equal-value differences are excluded
by the zero-difference test. Within either interval of \(V_2\)
nonzero differences have absolute value at most \(a-1\);
between its intervals the absolute differences run from
\(a+1\) to \(2a\). These are forbidden. The same holds for
\(V_3\) by translation, and \(V_4\) by its length.
Thus every safe residue, including large lifts, avoids every
equal-value pair. Every nonzero value has a zero option.
From \(V_2\), subtract \(a\) on \([2a+1,3a-1]\) or at
\(4a\) to land in \(V_1\), and at \(4a+1\) subtract \(c\)
to reach \(a\). From \(V_3\) subtract \(a\) to reach \(V_2\);
using a move to zero from the corresponding \(V_2\) heap
gives a move to one from the \(V_3\) heap. From \(V_4\),
subtract \(a,b,c\) to reach \(3,2,1\) respectively.
At \(a=2\), \(V_4\) is empty. All these witnesses
are legal first-period options and lift by periodicity.
Lemma~\ref{lem:reduction} proves the proposed full word,
whose least period is necessarily the least outcome period.
\end{proof}

The counting polynomial of all first-period realizing tables,
including nonminimal ones, is
\[
 \sum_{\substack{S\subseteq[1,p)\\S\ \mathrm{realizes}\ Z}}
 x^{|S|}=x^4(1+x)^{a-1}+x^{a+2}.
\]
The first term chooses any subset of \(I\) in addition to
\(B\); the second is \(C\) alone. There are \(2^{a-1}+1\)
such tables. For \(a=2\) both minima have size four, for
\(a=3\) they have consecutive sizes, and \(a=4\) yields
the two minima \(\{4,9,13,18\}\), \(\{4,9,10,11,12,13\}\)
at period 22. The unbounded size difference and the existence
of four-move shortest realizations with a common full nim
function are already present in Liu's different \(5a+1\)
family~\cite{liu}; the exact two-endpoint structure without
intermediate minimal sizes is the point here.

\section{The earliest missing cardinality for outcome classes}
For a realizable losing set of least period \(p\), let
\(\mathcal D(Z,p)\) denote its set of cardinalities of
inclusion-minimal tables.

\begin{proposition}\label{prop:19}
At period 19 the losing residues \(Z=\{0,2,9,12\}\)
give \(\mathcal D(Z,19)=\{5,7\}\).
\end{proposition}
\begin{proof}
Since 19 is prime and \(Z\) is nonempty and proper, no
nonidentity cyclic shift preserves \(Z\). Its safe residues
are \(\{1,4,5,6,8,11,13,14,15,18\}\).
The first-period winning heaps have the following menus
(using ordinary subtraction):
\begin{center}
\begin{tabular}{clclcl}
\toprule
\(n\)&\(H_n\)&\(n\)&\(H_n\)&\(n\)&\(H_n\)\\
\midrule
1&1&7&5&14&5,14\\
3&1&8&6,8&15&6,13,15\\
4&4&10&1,8&16&4,14\\
5&5&11&11&17&5,8,15\\
6&4,6&13&1,4,11,13&18&6,18\\
\bottomrule
\end{tabular}
\end{center}
The singleton menus force \(G=\{1,4,5,11\}\);
the only heaps not served are \(8,15,18\). Including 6
serves all three, so the only minimum containing 6
is \(G\cup\{6\}\). Omitting 6 forces 8 and 18,
and either 13 or 15. Thus precisely the three minima are
\[
 G\cup\{6\},\qquad G\cup\{8,13,18\},\qquad
 G\cup\{8,15,18\}.
\]
The menus give private witnesses for every move.
There are \(2^5+2\cdot3=38\) first-period
realizing tables, but no minimum of size six.
\end{proof}
This period-19 example does not have universally identical Grundy
values: direct recurrence gives values 2 and 3 at heap 14 in the
five- and seven-move realizations respectively.
The size gap refers strictly to minimal tables, not all realizations.

\begin{proposition}[Exact computational census]\label{prop:census}
For \(1\le p\le24\), there are 1,896 realizable losing
words of least period \(p\) taken together, and thirteen
have a missing minimal size. No missing size occurs below
period 19; the example of Proposition~\ref{prop:19}
is unique there. Each of the thirteen misses exactly one
integer between its minimum and maximum size.
\end{proposition}
The following enumeration proves the bounded claim
computationally. It considers all binary words with residue
zero losing and all move sets permitted by
Section~\ref{sec:reduction}, including the empty table
when \(p=1\). A word with a smaller period is discarded
by testing each proper divisor of \(p\): any cyclic shift
period implies a divisor period via the gcd.

\textbf{Menu enumeration.} For every word of exact period,
form the forbidden residues by taking the union of circular
shifts of \(Z\) by \(-z\), \(z\in Z\). For each safe move \(d\),
shift \(Z\) left by \(d\) and truncate at \(p\) to obtain
its ordinary first-period coverage. If the union of all
moves misses a winning heap, the word is unrealizable.
Otherwise enumerate all hitting sets using the following
complete partition: fix selected and available moves;
choose an uncovered heap; branch by the first available
witness for that heap included in a completion, excluding
all earlier witnesses from that branch. The branches are
disjoint and exhaustive. At a node with all heaps covered,
every subset of its remaining available moves completes the
table; only the already selected set can be minimal.
Test it for a private requirement for every move.

\textbf{Direct move enumeration.} Independently enumerate
every subset of \([1,p)\) and compute its win/loss recurrence
on \(0,\ldots,2p-1\). If the two length-\(p\) blocks agree,
all subsequent blocks agree by induction since every move is
less than \(p\). Conversely periodicity requires agreement.
Test smaller cyclic shifts for exact period. Check every
single deletion of a realizing table against recorded
outcomes of smaller tables; the monotone covering criterion
proves this suffices for minimality. Both programs return
identical complete sorted records, including counts and
individual minimum tables.
A third audit of feasible words uses incremental minimal
hitting sets: after adding a menu, retain old sets that
hit it, otherwise adjoin each possible witness and remove
supersets and duplicates. Every enlarged minimum contains
an earlier minimum and at most one newly necessary move,
so induction proves this procedure complete. A fourth
independent search generates the subsets of \([1,24)\)
once, decides least period through 24 by equality of initial
23-entry blocks at a positive shift \(1\le p\le24\).
Every move is at most 23, so from heap 23 onward the
outcome recurrence is determined by the previous 23 entries;
equality of such blocks implies equality at all subsequent
positions by induction. The search visits tables in
subset-compatible order and keeps each accepted table only
when none of the previously retained minima for the same
losing word is its subset. It matches the full records as well.

The computation yields the following totals (period-labelled
words, not rotation classes):
\begin{center}
\begin{tabular}{lr}
\toprule
Quantity&Total\\
\midrule
Raw words containing zero&16,777,215\\
Words of exact period&16,772,858\\
Realizable words of exact period&1,896\\
Realizing first-period tables&646,260\\
Inclusion-minimal tables&14,909\\
Words with a missing size&13\\
\bottomrule
\end{tabular}
\end{center}
The primitive-word count is independently given by
\(\sum_{p=1}^{24}\sum_{d\mid p}\mu(d)2^{p/d-1}\).
The per-period exceptional counts are
\begin{center}
\begin{tabular}{lrr}
\toprule
Period&Gapped classes&Of these, forcing full nim agreement\\
\midrule
1--18&0&0\\
19&1&0\\
20&1&0\\
21&0&0\\
22&3&2\\
23&6&2\\
24&2&2\\
\bottomrule
\end{tabular}
\end{center}
For the six full-agreement masks, all minimum tables give
the same first-period Grundy block, and all safe moves avoid
equal-value pairs on that block. Every realizing table
contains a minimum below \(p\), whose legal witnesses
remain available; all safe lifts preserve the exclusion test.
Lemma~\ref{lem:reduction} proves agreement for the complete
outcome class. For the other seven masks the independent
record exhibits distinct Grundy values from two realizations;
at period 20 the two values are 5 and 2 at heap 15.
This establishes period 22 as the earliest \emph{gapped
outcome class for which every outcome realization agrees
on all nim values}. It does not determine the earliest
gap among arbitrary full-nim classes obtained by subdividing
an outcome-equivalence class.

\section{Verification and scope}
The analytic proofs are the basis of
Theorems~\ref{thm:three} and~\ref{thm:gap}.
For Theorem~\ref{thm:three}, an independent AI-model/automated
verification pass, not external human refereeing,
replayed the finite reduction, sharp examples, least
periods of those examples and their realizing tables
in Lean 4.19.0; the universal theorem and equality
classification are paper proofs, not a claimed completed
formalization. The same AI-assisted verification pass independently enumerated
669,920 triples with largest move at most 160, checked
the classification's excluded triples by finite obstruction
witnesses valid for any period, and regenerated the
shortest-three catalog mentioned above. The computation
does not replace the unbounded proof. The original-unit analytic
classification reproof audited in that pass is reproduced in
Appendix~\ref{app:classification}; it does not rely on the finite
enumeration.

For Theorem~\ref{thm:gap}, the original Lean proof was
independently compiled in an AI-assisted verification pass with Lean 4.19.0 and checked against
the ordinary rules by an additional formal bridge,
including unrestricted tables, exact minima, mex and
least periods. The period-19 certificate was independently
formalized; the exhaustive absence of smaller counterexamples
is a computational result. The bounded census programs
agreed on exact per-mask minima and realization counts.
The archived sorted output has SHA-256
\begin{center}\small
\textnormal{4995f67cf01fb38ee7bfadbaa66a50a365f882e5c9947b13a5eb6cfab382a26c}.
\end{center}
All statements here concern ordinary positive subtraction
moves, a single normal-play heap, and pure periodicity,
not positive preperiods or games with a pass.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT was used to develop the mathematical arguments and exact enumerations. Separate AI-assisted review checked the two unbounded theorems and reproduced the bounded census; the period-19 certificate was independently formalized. The universal proofs and the finite census have different verification scopes, as described above. The computational and Lean files are not included in the source package for this manuscript.

\appendix
\section{The classification input, proved in the original integer moves}
\label{app:classification}
This appendix reproduces the already-audited original-unit derivation of the
nonadditive outcome classification needed above. Credit for the classification
belongs to Manabe~\cite[Theorem 54, Lemma 4 and Tables 1--2]{manabe}
and its predecessors. The reverse recurrence and the obstruction strategy
follow Manabe~\cite[\S\S4, 8]{manabe}, including the arithmetic witnesses
credited there to @jangsa. The residue split and direct checks include
nonprimitive triples and smallest move one. No external result about least
periods, reconstruction of high values or positive preperiods is assumed.
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\subsection{Statement}\label{statement}

Let integers satisfy \(0<a<b<c\), \(h=a+b\), \(c\ne h\), and \(\rho=c\bmod h\). Throughout, P means zero Grundy value, N means nonzero. Intervals are sets of integers. Define

\[
 R=\{0\le x<b:x\bmod 2a<a\},\qquad z(x)=1_{x\bmod h\in R}.
\]

The following alternatives exhaust all triples with \textbf{purely periodic outcomes}, hence in particular those with purely periodic full values. They also suffice for pure outcomes. Labels specify periods of the \emph{zero indicator}. No claim about least periods or high-value reconstruction is needed here.

\begin{itemize}
\tightlist
\item
  \textbf{H.} If \(a<b\le 2a\) and \(a\le\rho\le b\), or if \(\rho\in\{a,b\}\), the full word is already the two-move word for \(a,b\).
\item
  \textbf{A.} For \(b\le 2a\), take \(\rho=0\) or \(\rho>b\). For \(b>2a\), take \(\rho=b-2a\). Then \(c+a\) is an outcome period. Its first P-set is the base P-set below \(c\), with no P in \([c,c+a)\).
\item
  \textbf{B.} In each of the following three cases \(c+b\) is an outcome period. Below \(c\) the base word is unchanged. The remaining P-positions in the first period are exactly \[
    c+u,\qquad 0\le u<b,\quad u\notin R,\quad z(c+u)=1.
  \] In particular every P in that first period has residue in \(R\) modulo \(h\).

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    For \(b=(2t+1)a\), \(t\ge1\), every residue is allowed.
  \item
    For \(b=(2t+1)a+e\), \(t\ge0\), \(0<e\le a\), take \(\rho=2ja+u\) with \(0\le j\le t\) and \(e\le u\le a\).
  \item
    For \(b=2ta+e\), \(t\ge1\), \(0<e<a\), take \(\rho=(2j+1)a+u\) with \(0\le j\le t\), \(0\le u\le e\), and \(\rho\le b+e\). The last restriction only matters at \(j=t\), where it becomes \(a+u\le2e\).
  \end{enumerate}
\end{itemize}

The list allows overlap. Give H precedence, then A, then B. For odd multiples one can use B throughout. In particular, when \(b=(2t+2)a\) the second B case has \(e=a\), so the B residues remaining after H are \(3a,5a,\ldots,b-a\). At \(b=2a\) that list is empty. At \(a=1\) no partial blocks require rounding. There is no reduction of a competing table.

\subsection{Prefix and joins}\label{prefix-and-joins}

Write \(Y(x)=1\) for P and \(0\) for N in the triple. A position is P exactly when every legal option is N. For the pair \(a,b\) the first \(b\) positions alternate P and N in blocks of length \(a\), and \([b,h)\) is N by the \(b\)-move. The block repeats since the only possible new P-to-P differences at a join are \(h-a=b\) and \(h-b=a\), already prohibited. More generally, for a proposed outcome period \(p\) greater than every move, the actual initial block repeats if it has no P pair at distance \(p-d\) for each move \(d\). Indeed, the periodically extended set then has no internal move, while every initial N still has its legal P option in each later copy. Uniqueness follows by induction. In particular \(Y=z\) below \(c\).

For completeness the pair's full values on \([0,h)\) equal 0 on \(R\), 1 on \(R+a\), and 2 elsewhere. Below \(b\) this is immediate. In \([b,h)\) the \(b\)-option is 0 and the \(a\)-option has value 0 or 1, giving precisely the stated rule. The three classes have no difference \(a\) or \(b\) internally, so the same join test preserves the full mex. In H, the new move has residue \(a\) or \(b\), or all three value classes are intervals of length at most \(a\) with \(a\le\rho\le b\). In either case it cannot return the current value, and the old witnesses remain. This proves H.

For A the interval \([c,c+a)\) has P options by \(c\), so only the new difference \(c+a-b\) needs testing. Its smaller endpoint must be \(x\in R\cap[0,b-a)\). For \(\rho=b-2a\) the other endpoint has residue \(x-a\), impossible for another P. For \(b\le2a\) the other residue is \(2a+x\) if \(\rho=0\) and \(\rho-b+a+x\) if \(\rho>b\). These lie in \([a,h)\), disjoint from \(R\).

For B put \(D=[0,b)\setminus R\) and \(F=D\cap[b-a,b)\). On the \(h\)-circle, \(F\) consists precisely of points \(r\) with \(z(r)=z(r+a)=0\). Indeed, points of \(D\) advance to an even block unless they reach \([b,h)\), and all of \([b,h)\) advances to the first block. For \(0\le y<b\), a P at \(y\) kills \(c+y\), while \(y\in D\) puts \(y-a\) in \(R\), so the \(a\)-option of \(c+y\) is N. Thus \[
 Y(c+y)=(1-z(y))(1-z(c+y-b)).
\] Since \(-b\equiv a\pmod h\), the announced B description follows if \((F-\rho)\cap D=\varnothing\). For the join the sole new difference is \(c+b-a\), which would require a P at \(c+y\) with \(b-a\le y<b\). That is excluded by \((F+\rho)\cap R=\varnothing\).

Check both tests directly. Intervals in this paragraph are modulo \(h\).

\begin{itemize}
\tightlist
\item
  For an odd multiple, \(F\) is empty.
\item
  In B2, \(F=[(2t+1)a,b)\). Subtracting \(\rho\) gives an interval inside the even block starting at \(2(t-j)a\) because \(0\le a-u\le a-u+e\le a\). Adding \(\rho\) puts it in \([b,h)\) for \(j=0\), and otherwise in \((2j-1)a+[u-e,u)\), an odd block.
\item
  In B3, \(F=[(2t-1)a+e,2ta)\). Adding \(\rho\) gives a subset of \([b,h)\) for \(j=0\), and otherwise the interval \((2j-1)a+[u,a+u-e)\), in an odd block. Subtracting \(\rho\) gives \(2(t-j-1)a+[e-u,a-u)\) for \(j<t\), an even block. At \(j=t\) the resulting interval is \([(2t-1)a+2e-u,b-u)\), contained in \([2ta,b)\) because \(2e-u\ge a\).
\end{itemize}

These computations prove all sufficiency and prefix assertions.

\subsection{Why no alternative period can evade the list}\label{why-no-alternative-period-can-evade-the-list}

Suppose the outcomes have any period from 0. On its residue circle let \(K\) denote P and \(S=\{a,b,c\}\). Taking sufficiently large representatives gives the full forward recurrence. The union of \(K+d\) over \(d\in S\) equals the complement of \(K\), while the union of \(K-d\) lies in that complement. In inclusion-exclusion the singleton sizes agree, and each pair intersection agrees by shifting by minus the sum of its two moves. The forward triple intersection is a subset of the backward one. Indeed if every \(x-d\) is P, each \(x+s-d\) is N for \(s,d\in S\), so each \(x+s\) is P. Thus the forward union cannot be larger, and both unions coincide. This argument uses exactly three translates and permits repeated residues. We will contradict the resulting prohibition

\[
 \text{there is no }x\ge0\text{ for which }x,\ x+a,\ x+b,\ x+c\text{ are all N}. \tag{A.*}
\]

Here are our local evaluation rules for \(Y(c+y)\) when \(0\le y<c\), \(r=y\bmod h\).

\begin{itemize}
\tightlist
\item
  If \(r\in R\), then \(Y(c+y)=0\).
\item
  If \(r\in D\), then \(Y(c+y)=1-z(c+r-b)\) when \(y<b\) or \(r\in F\), and 1 otherwise.
\item
  If \(b\le r<h\), then \(Y(c+y)=z(c+r-h)\) when \(r-a\in F\), and 1 otherwise.
\end{itemize}

To verify the second rule beyond the first block, the \(a\)-option is N by its \(c\)-move, and the \(b\)-option is N in the same way if \(r\notin F\). For \(r\in F\) and \(y\ge h\), the \(b\)-option at offset \(y-b\) has residue \(r+a\in[b,h)\) for its offset. Its \(c\)-option is N and its \(b\)-option has a P \(c\)-option because \(r+a-b\in[0,a)\). Thus its indicator is \(1-Y(c+y-h)\), giving \(Y(c+y)=Y(c+y-h)\). The third rule follows since \(y-b\) is a base P, and the only undecided option has offset \(y-a\), with residue in \(R\) or \(F\). All applications below stay within these offset limits.

Two useful ways to violate (A.*) follow.

\textbf{Early test.} Take \(0\le y<b-a\) with \(z(y)=1\), \(r=(\rho+a+y)\bmod h\in F\), and \(z(c+r-b)=1\). Set \(x=c-b+y\). The first two positions are N in the prefix by \(r\in F\). The third has the P option \(y\), and the fourth is N by the second evaluation rule at offset \(x<c\).

\textbf{Paired test.} Suppose \(b>2a\), \(c>h\). Choose \(0\le y<a\) with \(b-a+y\in F\) and \(z(x)=z(x+2a)=1\) for \(x=c+y\). Then \(x,x+a,x+b\) are N. The first has P option \(y\), the second has P option \(x+a-b<c\), and the third uses the last evaluation rule with \(z(x-a)=0\). It suffices that one of \[
 x\ge2b,\qquad z(x-2a)=1,\qquad z(c+x-2b)=0 \tag{A.1}
\] holds. To see this, for \(b\le v<c\) with \(z(v-a)=z(v+a)=1\), \(c+v\) is P. Its \(c\)-option is N and each of its other options has a P \(c\)-option since \(z(v-b)=z(v+a)\). In the first case use \(v=x-b\), in the second \(v=x-a\), to give \(x+c\) a P option. In the third case if \(x<2b\), \(a<x-b<b\) and \(z(x-b)=z(x+a)=0\). The second evaluation rule gives \(Y(c+x-b)=1\).

\subsection{Exhaustion of residues outside the list}\label{exhaustion-of-residues-outside-the-list}

\textbf{Small second move.} For \(b\le2a\), only \(0<\rho<b-a\) is unlisted. Take \(y=\max(0,b-a-2\rho)\) in the early test. Then \(y<b-a\), \(r=a+\rho+y\in[a,b)=F\) and \(c+r-b\) has residue \(2\rho+y-(b-a)\in[0,a)\).

\textbf{Close third move.} Suppose \(b>2a\), \(c=b+d\), \(0<d<a\). Write \(b=ka+e\), \(0\le e<a\). For odd \(k\), \(e=0\) belongs to B1. For even \(k\), the only listed option is the terminal band B3, exactly \(d\le e\) and \(d+e\ge a\).

For odd \(k\) and \(e>0\), put \(y=\max(a-d,a-e)\). For even \(k\) and \(d>e\), put \(y=a-d\). Both give \(0\le y<a\), \(b-a+y\in F\), \(a\le d+y<2a\), and \(z(a+d+y)=1\). Indeed the odd case has \(k\ge3\), and the even case gives \(a+d+y=2a<b\). With \(x=c+y\) we get N at \(x,x+a\) by the \(c,b\) options respectively. Also \(Y(c+b-a+y)=1-z(c+y-a)=1\) as \(c+y-a\in[b,h)\), giving N at \(x+b\). For odd \(k\), put \(v=c+y-a\). Then \(b\le v<c\), \(v-a=(k-1)a+\max(d,e)\in R\), so the last evaluation rule gives \(Y(c+v)=1\). This gives N at \(x+c\). For even \(k\), \(Y(x+c-b)=Y(c+a)=1-z(a+d)=1\), also a contradiction.

For even \(k\) with \(d\le e\) and \(d+e<a\), take \(x=b\). The prefix gives N at \(x\), the \(c\)-options \(a-d,b-d\) give N at \(x+a,x+b\), and \(b-a\in F\) yields \(Y(c+b)=z(c-a)=0\).

For the remainder \(b>2a,c>h\). Odd multiples are covered. Use \(\rho=2ja+r\), \(0\le r<2a\), and split according to B2 or B3.

\subsubsection{\texorpdfstring{Shape B2, including all even multiples above \(2a\)}{Shape B2, including all even multiples above 2a}}\label{shape-b2-including-all-even-multiples-above-2a}

Here \(b=(2t+1)a+e,\ t\ge1,\ 0<e\le a\). We seek \(a-e\le y<a\) with \((\rho+y)\bmod h\) in \[
 I=\bigcup_{i=0}^{t-1}(2ia+[0,a))\ \cup\ (2ta+[e,a)).
\] Each such choice gives \(b-a+y\in F\) and \(z(x)=z(x+2a)=1\) at \(x=c+y\) by advancing one even block, wrapping in the last interval. If \(x<2b\) then \(c=h+\rho\), \(\rho>0\), \(\rho+y<h\). When \(\rho+y\ge 2a\), subtracting \(2a\) gives a base P, as required in (A.1). Otherwise \(\rho+y<a\) and \(\rho<e\). Reset \(y=a-1-\rho\), still allowed. Now \(c+x-2b=3a+\rho-1\) lies in the odd block \([3a,4a)\) and below \(b\), so (A.1) holds. Thus every such choice leads to a contradiction.

The following list gives choices on the unlisted residues where possible. Ignore the B2 bands \(e\le r\le a\) for \(j\le t\), and the points \(b-2a,b\).

\begin{itemize}
\tightlist
\item
  If \(j<t,\ r<e\), take \(y=a-e\).
\item
  If \(j<t-1,\ r>a\), take \(y=a-1\), advancing to the next even block. This also works at \(j=t-1\) for \(r>a+e\). Equality there is the point \(b-2a\) when \(e<a\).
\item
  If \(j=t,\ r<e<a\), take \(y=\max(a-e,e-r)\), reaching the final interval of \(I\).
\item
  For \(\rho>b\) take \(y=a-1\), wrapping to the initial interval. This includes any \(j=t+1\) with \(\rho\ne b\).
\end{itemize}

There are three exceptional ranges.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  For \(\rho=(2t-1)a+s,\ 0<s<e\), use the early test with \(y=a-s\). The required residue of \(c-b+y\) is \((2t+1)a\in F\), and adding \(c-b\) gives residue \((2t-2)a+(a+s-e)\in R\).
\item
  For \(e=a,\ \rho=2ta+s,\ 0<s<a\), use the early test with \(y=a-1-s\). The two residues are \(b-1\in F\) and \(2ta+s-1\in R\). The endpoint \(s=0\) is \(b-2a\). This accounts also for divisible \(\rho\) without a gcd argument.
\item
  For \(\rho=(2t+1)a+s,\ 0<s<e\), put \(v=\max(0,e-2s)\), so \(s+v<e\) and \(0\le2s+v-e<a\). Set \(x=c+a+v\). The \(b\)-option has residue \(a+s+v-e\in[0,a)\) and is below \(c\), giving N. The \(c\)-options from \(x+a,x+b\) are \(2a+v,h+v\), both P below \(c\).

  For the last neighbor \(x+c\), we prove its \(a\)-option \(2c+v\) is P. Its \(c\)-option is N by the initial P at \(v\). Its \(a\)-option is N by the P at \(c+v-a<c\) with residue \(2ta+s+v\). For its \(b\)-option apply the third evaluation rule at offset \(c+v-b<c\), with residue \(q=(2t+2)a+s+v\in[b,h)\), \(q-a\in F\). The resulting residue of \(c+q-h\) is \((2t+1)a+2s+v-e\), outside \(R\). Thus that option too is N and the four N positions are proved.
\end{enumerate}

These ranges are exhaustive because \(0\le j\le t+1\) and at \(j=t+1\) only \(r<e\) is possible, with \(\rho\ge b\). In particular \(e=a\) leaves the two multiples \(2ta=b-2a\) and \((2t+2)a=b\) already accounted for, and all odd multiples below \(b\) are B2.

\subsubsection{Shape B3}\label{shape-b3}

Here \(b=2ta+e,\ t\ge1,\ 0<e<a\), and \(0\le j\le t\). Seek \(0\le y<a-e\) with \((\rho+y)\bmod h\) in \[
 I=\bigcup_{i=0}^{t-2}(2ia+[0,a))\ \cup\ (2(t-1)a+[0,e))\ \cup\ (2ta+[0,e)).
\] Again \(b-a+y\in F\), and advancing \(2a\) preserves a base P at each listed point, wrapping from the last partial block. As before (A.1) holds unless \(c=h+\rho\), \(0<\rho\le\rho+y<a\). Put \(M=a\) for \(t\ge2\) and \(M=e\) for \(t=1\). Then \(\rho<M\), and reset \[
 y=\min(M-1-\rho,a-e-1).
\] This stays in range and \(\rho+y<M\). If \(\rho+y\ge a-e\), then \(x-2a=2ta+(e+\rho+y-a)\) is in the final partial block. Otherwise \(M=e\), \(t=1\), \(\rho+y=e-1\), so \(c+x-2b=b+\rho-1\) lies in \([b,h)\). This proves (A.1) in all cases.

It remains to dispense with the residues outside H, A and B3.

\begin{itemize}
\tightlist
\item
  For \(j<t,\ r<a\), use \(y=0\) unless \(j=t-1,\ r\ge e\). There \(r=e\) gives \(b-2a\) and \(r=e+s,\ 0<s<a-e\) uses the early test with \(y=a-e-1-s\). The residues are \(2ta-1\in F\) and \(2(t-1)a+s-1\in R\).
\item
  For \(j<t,\ r\ge a\), being outside the band requires \(r>a+e\), so \(y=2a-r\) reaches the next paired interval.
\item
  For \(j=t\), \(r<a+e\). Use \(y=0\) for \(r<e\), omit \(r=e\) since \(\rho=b\), and take \(y=a+e-r\) for \(r>2e\). This last choice wraps to 0. The remaining \(e<r\le2e\) must have \(r<a\) since \(r\ge a\) here is B3. Write \(s=r-e\), so \(0<s\le e,\ e+s<a\). Set \(x=c-s\), a prefix N at residue \(b\). Its first two future neighbors have P \(c\)-options \(a-s,b-s\). As \(b-a\in F\), \(Y(x+c)=z(c-a)=0\) because the residue is \((2t-1)a+e+s\). This supplies the last contradiction.
\end{itemize}

Thus (A.*) excludes every unlisted residue. No test prescribed an unknown period. This proves the input in precisely the outcome form needed. \(\square\)

\section*{Lean companion}
A scoped Lean 4 companion contains 10 named theorem statements. Exact full-Grundy minima, rank enumeration, and the one-block family are covered; the full shortest-three classification and earliest-period census are outside this formalization. The exact public \href{https://github.com/ZackaryLoevseth/q181-q247-subtraction-gap-lean/tree/03428551495cf63e756d2d24bcccc8799408bf45}{Lean source} and \href{https://github.com/ZackaryLoevseth/q181-q247-subtraction-gap-lean/actions/runs/52151867813}{independent mechanical preflight run} are available. This companion verifies only its stated Lean components, not the entire manuscript.


\begin{thebibliography}{9}
\bibitem{ho}
N.~B.~Ho, \emph{On the expansion of three-element subtraction sets},
arXiv:1202.2986v3, \url{https://arxiv.org/abs/1202.2986v3}.
\bibitem{liu}
Y.~Liu, \emph{Four moves suffice, yet arbitrarily many can be indispensable: Exact equivalence classes of pure subtraction games},
arXiv:2612.40476v1, \url{https://arxiv.org/abs/2612.40476v1}.
\bibitem{lomic}
\v{S}.~Lomi\v{c}, \emph{Taking and Breaking Games},
thesis, Czech Technical University in Prague, 2019,
\url{https://www.itspy.cz/wp-content/uploads/2019/10/49_prace.pdf}.
\bibitem{maki}
T.~Maki, \emph{Extremal elements of the family of subtraction sets with
common P-positions in subtraction games}, arXiv:2612.03786v1,
\url{https://arxiv.org/abs/2612.03786v1}.
\bibitem{manabe}
H.~Manabe, \emph{Purely Periodic Three-move Subtraction Games},
arXiv:2609.05358v3, \url{https://arxiv.org/abs/2609.05358v3}.
\end{thebibliography}
\end{document}